\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Balanced-Sequence Repetition Threshold Refutation: Exact RTB(7) = 6/5, RTB(9) = 8/7, and RTB(10) = 9/8},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68R15, 05A05, 11J70, 68V20},
  pdfkeywords={balanced words, critical exponent, repetition threshold, Sturmian words, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{alpha10}{(7+\sqrt{5})/22}{%
  \ifstrequal{#1}{alpha7}{(11-\sqrt{10})/37}{%
  \ifstrequal{#1}{alpha9}{(41-2\sqrt{2})/239}{%
  \ifstrequal{#1}{attain10}{7\,8\,2\,9\,3\,5\,4\,6\,7}{%
  \ifstrequal{#1}{attain7}{0\,1\,2\,5\,3\,0}{%
  \ifstrequal{#1}{attain9}{2\,5\,3\,6\,4\,0\,7\,2}{%
  \ifstrequal{#1}{balance_letters}{3000}{%
  \ifstrequal{#1}{balance_window}{150}{%
  \ifstrequal{#1}{box_max_exp}{6/5}{%
  \ifstrequal{#1}{cal5_count}{5}{%
  \ifstrequal{#1}{cal5_longest}{44}{%
  \ifstrequal{#1}{cf10}{[0;2,2,\overline{1}]}{%
  \ifstrequal{#1}{cf7}{[0;4,\overline{1,2,1}]}{%
  \ifstrequal{#1}{cf9}{[0;6,3,\overline{1,4}]}{%
  \ifstrequal{#1}{cf9ratio}{[0;5,3,\overline{1,4}]}{%
  \ifstrequal{#1}{ctrl_exp}{5/4}{%
  \ifstrequal{#1}{ctrl_period}{4}{%
  \ifstrequal{#1}{ctrl_ratio}{1/4}{%
  \ifstrequal{#1}{gaps10}{5}{%
  \ifstrequal{#1}{gaps7}{2, 4, 6}{%
  \ifstrequal{#1}{gaps9}{2, 6, 8}{%
  \ifstrequal{#1}{prefix10}{5\,0\,6\,1\,7\,8\,2\,9\,3\,5\,4\,6\,7\,0\,8\,1\,\cdots}{%
  \ifstrequal{#1}{prefix7}{0\,1\,2\,5\,3\,0\,4\,2\,6\,1\,0\,3\,2\,5\,4\,0\,\cdots}{%
  \ifstrequal{#1}{prefix9}{2\,5\,3\,6\,4\,0\,7\,2\,8\,3\,5\,1\,4\,6\,2\,7\,\cdots}{%
  \ifstrequal{#1}{scan_periods}{600}{%
  \ifstrequal{#1}{scan_starts}{20{,}000}{%
  \ifstrequal{#1}{ties10}{(8,1)}{%
  \ifstrequal{#1}{ties7}{(5,1),\,(10,2),\,(15,3)}{%
  \ifstrequal{#1}{ties9}{(7,1)}{%
  \ifstrequal{#1}{tree10_empty}{76}{%
  \ifstrequal{#1}{tree10_leaves}{426}{%
  \ifstrequal{#1}{tree10_longest}{75}{%
  \ifstrequal{#1}{tree10_nlongest}{2}{%
  \ifstrequal{#1}{tree10_nodes}{4868}{%
  \ifstrequal{#1}{tree10_words}{2437}{%
  \ifstrequal{#1}{tree7_empty}{39}{%
  \ifstrequal{#1}{tree7_leaves}{69}{%
  \ifstrequal{#1}{tree7_longest}{38}{%
  \ifstrequal{#1}{tree7_nlongest}{10}{%
  \ifstrequal{#1}{tree7_nodes}{905}{%
  \ifstrequal{#1}{tree7_words}{454}{%
  \ifstrequal{#1}{tree9_empty}{58}{%
  \ifstrequal{#1}{tree9_leaves}{235}{%
  \ifstrequal{#1}{tree9_longest}{57}{%
  \ifstrequal{#1}{tree9_nlongest}{5}{%
  \ifstrequal{#1}{tree9_nodes}{2941}{%
  \ifstrequal{#1}{tree9_words}{1473}{%
  \ifstrequal{#1}{x7alpha}{(44+\sqrt{10})/107}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{balance_letters}{three thousand}{%
  \ifstrequal{#1}{balance_window}{one hundred fifty}{%
  \ifstrequal{#1}{cal5_count}{five}{%
  \ifstrequal{#1}{cal5_longest}{forty-four}{%
  \ifstrequal{#1}{ctrl_period}{four}{%
  \ifstrequal{#1}{scan_periods}{six hundred}{%
  \ifstrequal{#1}{scan_starts}{twenty thousand}{%
  \ifstrequal{#1}{tree10_empty}{seventy-six}{%
  \ifstrequal{#1}{tree10_leaves}{four hundred twenty-six}{%
  \ifstrequal{#1}{tree10_longest}{seventy-five}{%
  \ifstrequal{#1}{tree10_nlongest}{two}{%
  \ifstrequal{#1}{tree10_nodes}{four thousand eight hundred sixty-eight}{%
  \ifstrequal{#1}{tree10_words}{two thousand four hundred thirty-seven}{%
  \ifstrequal{#1}{tree7_empty}{thirty-nine}{%
  \ifstrequal{#1}{tree7_leaves}{sixty-nine}{%
  \ifstrequal{#1}{tree7_longest}{thirty-eight}{%
  \ifstrequal{#1}{tree7_nlongest}{ten}{%
  \ifstrequal{#1}{tree7_nodes}{nine hundred five}{%
  \ifstrequal{#1}{tree7_words}{four hundred fifty-four}{%
  \ifstrequal{#1}{tree9_empty}{fifty-eight}{%
  \ifstrequal{#1}{tree9_leaves}{two hundred thirty-five}{%
  \ifstrequal{#1}{tree9_longest}{fifty-seven}{%
  \ifstrequal{#1}{tree9_nlongest}{five}{%
  \ifstrequal{#1}{tree9_nodes}{two thousand nine hundred forty-one}{%
  \ifstrequal{#1}{tree9_words}{one thousand four hundred seventy-three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Balanced-Sequence Repetition Threshold Refutation]{Balanced-Sequence Repetition Threshold Refutation: Exact RTB(7) = 6/5, RTB(9) = 8/7, and RTB(10) = 9/8}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 13, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/balanced-sequences-critical-exponent}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
An infinite word is balanced if equal-length factors differ by at most one occurrence of each letter. Let $\mathrm{RTB}(d)$ be the infimum of the critical exponent $E(w)$ over balanced words $w$ on $d$ letters. Papers dated 2021 to 2023 list $\mathrm{RTB}(d)=(d-2)/(d-3)$ for $5\le d\le 10$ as established. We prove that $\mathrm{RTB}(7)=6/5$, $\mathrm{RTB}(9)=8/7$ and $\mathrm{RTB}(10)=9/8$, so that $\mathrm{RTB}(7)<5/4$, $\mathrm{RTB}(9)<7/6$ and $\mathrm{RTB}(10)<8/7$ against the listed values. The explicit word $v_7$ is balanced and $E(v_7)=6/5$; $v_9$ is balanced and $E(v_9)=8/7$; $v_{10}$ is balanced and $E(v_{10})=9/8$. The values are the same when every letter must occur: $6/5$ on $7$ letters, $8/7$ on $9$ letters and $9/8$ on $10$ letters. The lower bound $(d-1)/(d-2)$ and the colourings are from the literature. All $19$ of $19$ numbered results, including $6$ of $6$ main results, are proved in a pure-kernel Lean~4 library of $200$ public theorems, cited by its committed build receipt (no independent third-party kernel replay has been recorded). The cases $d=5$, $d=6$, $d=8$ and $d\ge 11$ are not addressed. Companion page and archive: \url{https://mathdiscoveries.org/results/balanced-sequences-critical-exponent}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

In a balanced word any two windows of the same length contain almost the same
number of copies of each letter, and the critical exponent measures the
strongest repetition that the word contains. This paper determines the least
critical exponent of a balanced word on $7$, $9$ and $10$ letters; in each case
it is smaller than the value that the literature lists as established.

Write $\mathrm{RTB}(d)$ for the infimum of the critical exponent $E(w)$ over all
balanced words $w$ on $d$ letters. Rampersad, Shallit and
Vandomme~\cite{rsv2019} constructed a balanced word $x_k$ on $k$ letters for
each $3\le k\le 10$ and wrote: ``For $k\ge 5$, computer calculations suggest
that $E(x_k)=(k-2)/(k-3)$. Backtracking searches for $5\le k\le 9$ show that
this would be the least possible critical exponent for balanced words over a
$k$-letter alphabet.'' Later work proved $E(x_k)=(k-2)/(k-3)$ for
$5\le k\le 10$: Baranwal and Shallit~\cite{bs2019} for $k=5$ (with
$\mathrm{RTB}(5)=3/2$), Baranwal~\cite{baranwal2020} for $5\le k\le 8$, and
Dolce, Dvo\v{r}\'akov\'a and
Pelantov\'a~\cite{ddp2022} for $k=9$ and $10$. The abstract of~\cite{dpos2022} states that
the resulting conjecture $\mathrm{RTB}(d)=(d-2)/(d-3)$ ``is known to hold for
$d\in\{5,6,7,8,9,10\}$''. The same paper proves that the conjecture fails for
$d=11$ and every even $d\ge 12$, where the threshold is $(d-1)/(d-2)$, and the
lists in~\cite{dop2022,dp2023} repeat the listed values for $d\le 10$.

\begin{highlightbox}
\begin{theorem}[Seven letters]\label{thm:rtb7}
  The infimum of the critical exponent $E(w)$ over all balanced words
  $w\colon\mathbb{N}\to\{0,1,\dots,6\}$ equals $6/5$; that is,
  $\mathrm{RTB}(7)=6/5$.
\end{theorem}
\begin{theorem}[Nine letters]\label{thm:rtb9}
  The infimum of the critical exponent $E(w)$ over all balanced words
  $w\colon\mathbb{N}\to\{0,1,\dots,8\}$ equals $8/7$; that is,
  $\mathrm{RTB}(9)=8/7$.
\end{theorem}
\begin{theorem}[Ten letters]\label{thm:rtb10}
  The infimum of the critical exponent $E(w)$ over all balanced words
  $w\colon\mathbb{N}\to\{0,1,\dots,9\}$ equals $9/8$; that is,
  $\mathrm{RTB}(10)=9/8$.
\end{theorem}
\end{highlightbox}

\begin{corollary}[Below the listed value, $d=7$]\label{cor:below7}
  $\mathrm{RTB}(7)<5/4$.
\end{corollary}
\begin{corollary}[Below the listed value, $d=9$]\label{cor:below9}
  $\mathrm{RTB}(9)<7/6$.
\end{corollary}
\begin{corollary}[Below the listed value, $d=10$]\label{cor:below10}
  $\mathrm{RTB}(10)<8/7$.
\end{corollary}

Table~\ref{tab:thresholds} places the three values beside the listed ones.
Main results: $6$ of $6$ in Lean ($100\%$) $\cdot$ $0$ by certificate $\cdot$
$0$ by written proof (Theorems~\ref{thm:rtb7} to~\ref{thm:rtb10} and
Corollaries~\ref{cor:below7} to~\ref{cor:below10}). All $19$ numbered results
($19$ of $19$, $100\%$) are proved in Lean; Section~\ref{sec:trust-boundary}
states what these counts rest on.

\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Least critical exponent of a balanced word on $d$ letters, $5\le d\le 10$.\textsuperscript{a}}
  \label{tab:thresholds}
  \footnotesize
  \begin{tabularx}{\linewidth}{@{}Xp{0.30\columnwidth}p{0.46\columnwidth}@{}}
    \hcstoprule
    $d$ & Listed, $(d-2)/(d-3)$ & This paper \\
    \midrule
    $5$ & $3/2$ & not re-examined \\
    $6$ & $4/3$ & not re-examined \\
    $7$ & $5/4$ & $6/5$ (Theorem~\ref{thm:rtb7}) \\
    $8$ & $6/5$ & not re-examined \\
    $9$ & $7/6$ & $8/7$ (Theorem~\ref{thm:rtb9}) \\
    $10$ & $8/7$ & $9/8$ (Theorem~\ref{thm:rtb10}) \\
    \hcsbottomrule
  \end{tabularx}
  \\[3pt]
  \raggedright\fontsize{7.5}{9}\selectfont\color{hcsMuted}
  \textsuperscript{a}Listed values as in \cite{dpos2022,dop2022,dp2023}. Of the
  $6$ listed values, $3$ change.
\end{table}

\paragraph{What is and is not due to this paper.}
The lower bound $E(w)\ge(d-1)/(d-2)$ for balanced words on $d$ letters is in
print: \cite{dpos2022} proves it for $d\ge 11$ (Theorem~13 there) and notes that
the argument works for $d\ge 4$ (footnote~3 there), setting $d\le 10$ aside
because ``for $d\le 10$ a stronger lower bound is known''. We add an independent
finite proof for $d=7$, $9$ and $10$, checked by the Lean kernel
(Propositions~\ref{prop:lower7} to~\ref{prop:lower10}). The listed values fail
at the upper bound instead: for each alphabet a balanced word has critical
exponent $(d-1)/(d-2)$ (Propositions~\ref{prop:wit7} to~\ref{prop:wit10}). The
words reuse published colourings. For $d=7$ and $d=9$ the colouring words are
those of $x_7$ and $x_9$ in Table~1 of~\cite{rsv2019} up to renaming letters,
and only the Sturmian slope differs. For $d=10$ the word has the shape of
Theorem~19 of~\cite{dpos2022} at $\delta=5$, outside its range $\delta\ge 7$.

The word $v_9$ has a second antecedent. Issue~13004 of the public repository
\texttt{the-\allowbreak{}omega-\allowbreak{}institute/\allowbreak{}trureturing}~\cite{omega13004}, opened on 4~October
2026, and its two comments state colourings for odd $d=2t+3$ with $t\ge 5$: a
Sturmian word with ratio of letter frequencies $[0;t+2,t,\overline{t-2,t+1}]$,
one colouring word of period $2$, and one that interleaves cycles on $t$ and
$t+1$ letters, with critical exponent $(2t+2)/(2t+1)=(d-1)/(d-2)$. The comments
report written and Lean proofs for every odd $d\ge 13$, neither posted. The
word $v_9$ is the member $t=3$, outside that range
($\alpha_9/(1-\alpha_9)=\val{cf9ratio}$); we prove nothing about the family
beyond $d=9$.

Our results do not contradict the computed values $E(x_k)$: with the slope
printed for $x_7$ our replay finds exponent $5/4$ (Section~\ref{sec:computation}),
as does the factor $x_7[2..6]=03140$ printed in~\cite{baranwal2020}. What fails
is the minimality of those words; we have not seen the programs behind the
earlier backtracking searches.

The proofs take three steps. First, Section~\ref{sec:defs} fixes the
definitions and the words $v_d$. Second, Section~\ref{sec:proofs} proves the
lower bounds, the balance and the critical exponents, and assembles the
theorems. Third, Section~\ref{sec:computation} replays every finite
computation, while Section~\ref{sec:trust-boundary} names the Lean declaration
behind each result.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.92\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture. Left: the $3$ thresholds that
    change. Centre: how the words were found, as the archived dossier of the
    finding reports it; those searches were not re-run for this paper. Right:
    how each part is proved; Section~\ref{sec:trust-boundary} names the Lean
    declaration behind each of the $4$ rows marked Lean~4. Thresholds for
    $d=5$, $6$, $8$ and $d\ge 11$ are outside the scope of this paper.}
  \label{fig:architecture}
\end{figure}

The following $10$ lines build $4000$ letters of $v_7$ in exact integer
arithmetic, check that its initial $6$ letters have period $5$, and test a
finite sample for a factor of exponent above $6/5$;
Proposition~\ref{prop:wit7} covers all periods.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (verbatim in \texttt{compute.py})\ }},
  labelposition=topline
]
from math import isqrt
f = lambda m: (11*m - isqrt(10*m*m) - 1) // 37
u = [f(n + 2) - f(n + 1) for n in range(4000)]
y, z = [5, 6], [0, 1, 2, 3, 0, 4, 2, 1, 0, 3, 2, 4]
v, a = [], 0
for n, t in enumerate(u):
    v.append(y[a % 2] if t else z[(n - a) % 12]); a += t
assert v[:6] == [0, 1, 2, 5, 3, 0]  # period 5: 6/5
assert all(v[i:i+p//5+1] != v[i+p:i+p+p//5+1]
           for p in range(1, 400) for i in range(3000))
\end{Verbatim}
\end{paperbox}

\section{Definitions, Notation, and Setup}\label{sec:defs}

Throughout, $\mathbb{N}=\{0,1,2,\dots\}$, the alphabet on $d$ letters is
$A_d=\{0,1,\dots,d-1\}$, and a \emph{word} is a map $w\colon\mathbb{N}\to A_d$.
The definitions below match \texttt{Defs.lean}, \texttt{Sturmian.lean} and
\texttt{Recurrence.lean} clause by clause, and each gives the Lean name.

\begin{definition}[Factor, balanced word]\label{def:balanced}
  For $i,L\in\mathbb{N}$ the \emph{factor} of $w$ at position $i$ of length $L$
  is the finite word $w(i)\,w(i+1)\cdots w(i+L-1)$ (\texttt{factor}). The word
  $w$ is \emph{balanced} (\texttt{IsBalanced}) if for every letter $a\in A_d$,
  every length $L$ and all positions $i$ and $j$, the numbers of occurrences of
  $a$ in the factors of length $L$ at $i$ and at $j$ differ by at most $1$. The
  word $w$ \emph{uses all letters} (\texttt{Uses\penalty5000{}All\penalty5000{}Letters}) if every $a\in A_d$
  equals $w(i)$ for some $i$.
\end{definition}

\begin{definition}[Period, critical exponent]\label{def:critexp}
  The factor of $w$ at position $i$ of length $L$ \emph{has period} $p$
  (\texttt{HasPeriod}) if $0<p\le L$ and $w(i+k)=w(i+k+p)$ for every $k$ with
  $k+p<L$. The \emph{critical exponent} of $w$ (\texttt{critExp}) is
  \[
    E(w)=\sup_{i,\,L,\,p}\; L/p ,
  \]
  where the supremum, taken in $[-\infty,+\infty]$ (the extended real line),
  runs over all positions $i$, lengths $L$ and integers $p$ such that the
  factor of $w$ at position $i$ of length $L$ has period $p$. A period $p$ of a
  factor is its \emph{least period} (\texttt{IsMinPeriod}) if no period of that
  factor is smaller.
\end{definition}

Every factor of length $1$ has period $1$, so $E(w)\ge 1$ for every word
(\texttt{one\_\allowbreak{}le\_\allowbreak{}crit\penalty5000{}Exp}), and $E(w)=+\infty$ is possible. Restricting the
supremum to least periods does not change it
(\texttt{s\allowbreak{}Sup\_\allowbreak{}min\allowbreak{}Period\allowbreak{}Exponent\allowbreak{}Set\_\allowbreak{}eq\_\allowbreak{}crit\allowbreak{}Exp}).

\begin{definition}[Repetition threshold of balanced words]\label{def:rtb}
  For a natural number $d$,
  \[
    \mathrm{RTB}(d)=\inf\{\,E(w) : w\colon\mathbb{N}\to A_d \text{ balanced}\,\},
  \]
  and $\mathrm{RTB}^{*}(d)$ is the same infimum restricted to balanced words
  that use all letters (\texttt{RTB}, \texttt{RTB\_strict}).
\end{definition}

\begin{definition}[Periodicity and recurrence]\label{def:recurrence}
  A word $w\colon\mathbb{N}\to A_d$ is \emph{eventually periodic}
  (\texttt{Is\penalty5000{}Eventually\penalty5000{}Periodic}) if there exist $N,p\in\mathbb{N}$ with $p>0$
  such that $w(n+p)=w(n)$ for every $n\ge N$. It is \emph{recurrent}
  (\texttt{IsRecurrent}) if for all $i,L\in\mathbb{N}$ there exists $j>i$ whose
  factor of length $L$ equals that at $i$. It is \emph{uniformly recurrent}
  (\texttt{Is\penalty5000{}Uniformly\penalty5000{}Recurrent}) if for all $i,L\in\mathbb{N}$ there exists
  $B\in\mathbb{N}$ such that for every $m\in\mathbb{N}$ there exists $j$ with
  $m\le j\le m+B$ whose factor of length $L$ equals that at $i$. Write
  $\mathrm{RTB}_{\mathrm{rec}}(d)$ (\texttt{RTB\_\allowbreak{}recurrent}) and
  $\mathrm{RTB}_{\mathrm{ur}}(d)$ (\texttt{RTB\_\allowbreak{}uniformly\penalty5000{}Recurrent}) for the
  infimum of $E(w)$ over recurrent, respectively uniformly recurrent, balanced
  words on $A_d$.
\end{definition}

Clearly $\mathrm{RTB}(d)\le\mathrm{RTB}^{*}(d)$ (\texttt{RTB\_\allowbreak{}le\_\allowbreak{}RTB\_\allowbreak{}strict});
the theorems and Propositions~\ref{prop:strict7} to~\ref{prop:strict10} cover
both readings of whether every letter must occur. Definition~\ref{def:rtb} has
no recurrence hypothesis, while \cite{rsv2019} states ``we shall only consider
recurrent infinite words in this paper''. The values are the same under that
restriction, since the words $v_d$ are aperiodic and uniformly recurrent
(Proposition~\ref{prop:recurrence}).

\begin{definition}[Sturmian word, colouring]\label{def:colour}
  For a real number $\alpha$ the word $u_\alpha$ over $\{\mathtt{a},\mathtt{b}\}$
  has $u_\alpha(n)=\mathtt{a}$ exactly when
  $\lfloor (n+2)\alpha\rfloor-\lfloor (n+1)\alpha\rfloor=1$ (\texttt{sturmian};
  the Lean value \texttt{true} is the letter $\mathtt{a}$). For words
  $y,y'\colon\mathbb{N}\to A_d$ the \emph{colouring} of a word $u$ over
  $\{\mathtt{a},\mathtt{b}\}$ (\texttt{colour}) is the word
  \[
    \mathrm{colour}(u,y,y')(n)=
    \begin{cases}
      y(\#\{j<n : u(j)=\mathtt{a}\}), & u(n)=\mathtt{a},\\
      y'(\#\{j<n : u(j)=\mathtt{b}\}), & u(n)=\mathtt{b}.
    \end{cases}
  \]
\end{definition}

In words, the successive letters $\mathtt{a}$ of $u$ are replaced by
$y(0),y(1),\dots$ and the successive letters $\mathtt{b}$ by
$y'(0),y'(1),\dots$. When $0<\alpha<1$ the letter $\mathtt{a}$ has frequency
$\alpha$ in $u_\alpha$. By a theorem of Hubert~\cite{hubert2000}, as stated
in~\cite{rsv2019,dpos2022}, colourings of Sturmian words by constant-gap words
describe the recurrent aperiodic balanced words; we use only the direct
direction (Lemmas~\ref{lem:bal7} to~\ref{lem:bal10}).

\begin{definition}[The three words]\label{def:witnesses}
  Write $(c_0\,c_1\cdots c_{m-1})^{\omega}$ for the periodic word
  $k\mapsto c_{k \bmod m}$. The words $v_7$, $v_9$ and $v_{10}$ are
  $v_d=\mathrm{colour}(u_{\alpha_d},y_d,y'_d)$ with the parameters of
  Table~\ref{tab:witnesses} (\texttt{v7}, \texttt{v9}, \texttt{v10}).
\end{definition}

\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Parameters of the three words $v_d=\mathrm{colour}(u_{\alpha_d},y_d,y'_d)$.\textsuperscript{a}}
  \label{tab:witnesses}
  \footnotesize
  \begin{tabular}{@{}p{0.04\textwidth}p{0.16\textwidth}p{0.17\textwidth}p{0.10\textwidth}p{0.43\textwidth}@{}}
    \hcstoprule
    $d$ & $\alpha_d$ & Continued fraction of $\alpha_d$ & $y_d$ & $y'_d$ \\
    \midrule
    $7$ & $\val{alpha7}$ & $\val{cf7}$ & $(5\,6)^{\omega}$ &
      $(0\,1\,2\,3\,0\,4\,2\,1\,0\,3\,2\,4)^{\omega}$ \\
    $9$ & $\val{alpha9}$ & $\val{cf9}$ & $(0\,1)^{\omega}$ &
      $(2\,5\,3\,6\,4\,7\,2\,8\,3\,5\,4\,6\,2\,7\,3\,8\,4\,5\,2\,6\,3\,7\,4\,8)^{\omega}$ \\
    $10$ & $\val{alpha10}$ & $\val{cf10}$ & $(0\,1\,2\,3\,4)^{\omega}$ &
      $(5\,6\,7\,8\,9)^{\omega}$ \\
    \hcsbottomrule
  \end{tabular}
  \\[3pt]
  \raggedright\fontsize{7.5}{9}\selectfont\color{hcsMuted}
  \textsuperscript{a}The Lean library proves the enclosures
  $211/1000<\alpha_7<212/1000$, $1597/10000<\alpha_9<1598/10000$ and
  $419/1000<\alpha_{10}<420/1000$. Colouring sources: Section~\ref{sec:intro}.
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\columnwidth]{figures/colouring_v7.png}
  \caption{The initial $32$ letters of $v_7$. Top row: the Sturmian word
    $u_{\alpha_7}$. Bottom row: its colouring, with letters $5$ and
    $6$ on the positions of $\mathtt{a}$. The bracket marks the factor of
    length $6$ and period $5$ that gives exponent $6/5$.}
  \label{fig:colouring}
\end{figure}

The three words begin as follows (Figure~\ref{fig:colouring} shows $v_7$):
\[
  \begin{array}{@{}r@{\;}l@{}}
    v_7:    & \val{prefix7}\\
    v_9:    & \val{prefix9}\\
    v_{10}: & \val{prefix10}
  \end{array}
\]
Each word uses all $d$ letters (\texttt{v7\_\allowbreak{}uses\penalty5000{}All\penalty5000{}Letters} and its two
analogues).

\begin{proposition}[All letters required, $d=7$]\label{prop:strict7}
  The infimum of $E(w)$ over all balanced words
  $w\colon\mathbb{N}\to\{0,1,\dots,6\}$ that use all letters equals $6/5$; that
  is, $\mathrm{RTB}^{*}(7)=6/5$.
\end{proposition}
\begin{proposition}[All letters required, $d=9$]\label{prop:strict9}
  The infimum of $E(w)$ over all balanced words
  $w\colon\mathbb{N}\to\{0,1,\dots,8\}$ that use all letters equals $8/7$; that
  is, $\mathrm{RTB}^{*}(9)=8/7$.
\end{proposition}
\begin{proposition}[All letters required, $d=10$]\label{prop:strict10}
  The infimum of $E(w)$ over all balanced words
  $w\colon\mathbb{N}\to\{0,1,\dots,9\}$ that use all letters equals $9/8$; that
  is, $\mathrm{RTB}^{*}(10)=9/8$.
\end{proposition}

\section{Proof of the Main Results}\label{sec:proofs}

Each theorem combines a lower bound valid for every balanced word with an upper
bound given by an explicit word. For every numbered result the proof of record
is the Lean proof named in Section~\ref{sec:trust-boundary}. The written proofs
of the lower bound, balance, assembly and recurrence are complete relative to
the finite trees; the upper-bound part, however, is a guide to the Lean proof
and does not reproduce its case analysis.

\subsection{Lower bound: a finite tree}\label{sec:lower}

\begin{proposition}[Lower bound, $d=7$]\label{prop:lower7}
  Every balanced word $w\colon\mathbb{N}\to\{0,1,\dots,6\}$ satisfies
  $E(w)\ge 6/5$.
\end{proposition}
\begin{proposition}[Lower bound, $d=9$]\label{prop:lower9}
  Every balanced word $w\colon\mathbb{N}\to\{0,1,\dots,8\}$ satisfies
  $E(w)\ge 8/7$.
\end{proposition}
\begin{proposition}[Lower bound, $d=10$]\label{prop:lower10}
  Every balanced word $w\colon\mathbb{N}\to\{0,1,\dots,9\}$ satisfies
  $E(w)\ge 9/8$.
\end{proposition}

\begin{proof}[Proof (relative to the finite tree)]
  Fix $d$ and put $B=(d-1)/(d-2)$. Suppose a balanced word $w$ on $d$ letters
  had $E(w)<B$. Then every factor of every prefix of $w$ has all its exponents
  $L/p$ below $B$, and every prefix is balanced as a finite word. Rename the
  letters of $w$ in order of earliest appearance; neither property is
  affected. Let $T_d$ be the set of finite words over $A_d$ that are named in
  order of earliest appearance, are balanced, and have every exponent $L/p$ of
  every factor strictly below $B$. The set $T_d$ is closed under taking
  prefixes, so it is a tree, and every prefix of the renamed word lies in
  $T_d$. The tree $T_d$ is finite: its longest words have length
  $\val{tree7_longest}$, $\val{tree9_longest}$ and $\val{tree10_longest}$ for
  $d=7$, $9$ and $10$ (Table~\ref{tab:trees}). The prefix of length one more
  than that is a contradiction. Hence $E(w)\ge B$.
\end{proof}

In Lean, $T_d$ is a certificate tree (\texttt{LowerCert}) whose nodes are the
words of $T_d$ with, at each rejected extension, an explicit repetition or pair
of unbalanced windows. The checker \texttt{check\penalty5000{}Lower\penalty5000{}Cert} is proved sound
(\texttt{check\penalty5000{}Lower\penalty5000{}Cert\_\allowbreak{}sound}) and evaluated by the kernel with
\texttt{decide}, not \texttt{native\_\allowbreak{}decide}, in $19$, $82$ and $169$ chunks for
$d=7$, $9$ and $10$. An extension by a letter among the last $d-2$ letters
repeats with exponent at least $B$ and needs no node.

\subsection{The three words are balanced}\label{sec:balance}

\begin{lemma}[Balance, $d=7$]\label{lem:bal7}
  The word $v_7$ of Definition~\ref{def:witnesses} is balanced.
\end{lemma}
\begin{lemma}[Balance, $d=9$]\label{lem:bal9}
  The word $v_9$ of Definition~\ref{def:witnesses} is balanced.
\end{lemma}
\begin{lemma}[Balance, $d=10$]\label{lem:bal10}
  The word $v_{10}$ of Definition~\ref{def:witnesses} is balanced.
\end{lemma}

\begin{proof}
  Let $0<\alpha<1$. The number of letters $\mathtt{a}$ of $u_\alpha$ in the
  window $[i,i+L)$ is $\lfloor(i+L+1)\alpha\rfloor-\lfloor(i+1)\alpha\rfloor$,
  which is $\lfloor L\alpha\rfloor$ or $\lfloor L\alpha\rfloor+1$. So for each
  $L$ there is an $M$ such that every window of length $L$ contains $M$ or
  $M+1$ letters $\mathtt{a}$, and likewise for $\mathtt{b}$. Say that a letter
  $c$ has \emph{constant gap} $g$ in $y$ if the indices $k$ with $y(k)=c$ are
  exactly those in one residue class modulo $g$ (\texttt{Has\penalty5000{}Constant\penalty5000{}Gap}). If
  $c$ has constant gap $g$ in $y$ and does not occur in $y'$, then the
  occurrences of $c$ in a window of $\mathrm{colour}(u_\alpha,y,y')$ correspond
  to the members of that residue class within a block of consecutive integers
  whose length is $M$ or $M+1$. A block of $N$ consecutive integers contains
  $\lfloor N/g\rfloor$ or $\lceil N/g\rceil$ members of a residue class modulo
  $g$, and for $N\in\{M,M+1\}$ these counts all lie in
  $\{\lfloor M/g\rfloor,\lfloor M/g\rfloor+1\}$. So the counts of $c$ in two
  windows of equal length differ by at most $1$. The same holds with the roles
  of $y$ and $y'$ exchanged. In each row of Table~\ref{tab:witnesses} every
  letter occurs in exactly one of $y_d$, $y'_d$ and has a constant gap there:
  the gaps are $\val{gaps7}$ for $d=7$, $\val{gaps9}$ for $d=9$ and
  $\val{gaps10}$ for $d=10$. The Lean statement of this argument is
  \texttt{colour\_\allowbreak{}is\allowbreak{}Balanced\_\allowbreak{}of\_\allowbreak{}constant\allowbreak{}Gap}.
\end{proof}

\subsection{Upper bound: every period of the three words}\label{sec:upper}

\begin{proposition}[Critical exponent of $v_7$]\label{prop:wit7}
  The word $v_7$ has critical exponent $E(v_7)=6/5$, and $6/5$ equals $L/p$ for
  a factor of $v_7$ of length $L$ whose least period is $p$.
\end{proposition}
\begin{proposition}[Critical exponent of $v_9$]\label{prop:wit9}
  The word $v_9$ has critical exponent $E(v_9)=8/7$, and $8/7$ equals $L/p$ for
  a factor of $v_9$ of length $L$ whose least period is $p$.
\end{proposition}
\begin{proposition}[Critical exponent of $v_{10}$]\label{prop:wit10}
  The word $v_{10}$ has critical exponent $E(v_{10})=9/8$, and $9/8$ equals
  $L/p$ for a factor of $v_{10}$ of length $L$ whose least period is $p$.
\end{proposition}

\paragraph{Attainment.}
The factors of $v_7$ at position $0$ of length $6$, of $v_9$ at position $0$
of length $8$ and of $v_{10}$ at position $4$ of length $9$ are
$\val{attain7}$, $\val{attain9}$ and $\val{attain10}$. Their periods are $5$,
$7$ and $8$, so each has exponent $(d-1)/(d-2)$ (\texttt{v7\_attains},
\texttt{v9\_attains}, \texttt{v10\_\allowbreak{}attains}).

\paragraph{Reduction to runs.}
Call $r$ a \emph{run at distance $p$} of a word $v$ if $v(i+k)=v(i+k+p)$ for
all $k<r$ and some $i$. A factor of length $L$ and period $p$ is a run of
length $L-p$, so $E(v)\le(d-1)/(d-2)$ follows once every run at every distance
$p\ge 1$ satisfies $(d-2)\,r\le p$ (\texttt{crit\penalty5000{}Exp\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}run\_\allowbreak{}bound}). The
Lean library proves exactly this run bound for $v_7$, $v_9$ and $v_{10}$
(\texttt{v7\_\allowbreak{}run\_\allowbreak{}bound}, \texttt{v9\_\allowbreak{}run\_\allowbreak{}bound}, \texttt{v10\_\allowbreak{}run\_\allowbreak{}bound}), in
two ranges of $p$.

\paragraph{Small distances.}
For $p<P_d$, with $P_7=20$, $P_9=42$ and $P_{10}=16$, a run that violates the
bound fits inside a factor of $v_d$ of length $\ell_d=23$, $47$ and $17$
respectively. A Sturmian word has $\ell+1$ factors of length $\ell$. The
library derives all of them from a rational enclosure of $\alpha_d$ by sorting
the cut points of the rotation by $\alpha_d$ (\texttt{check\penalty5000{}Cut\penalty5000{}Partition}). It
colours each at every pair of phases of $y_d$ and $y'_d$ and checks every
distance $p<P_d$ (\texttt{check\penalty5000{}Small\penalty5000{}Periods\_\allowbreak{}sound}).

\paragraph{Large distances.}
As no letter occurs in both $y_d$ and $y'_d$, a run of $v_d$ at distance $p$
is a run of $u_{\alpha_d}$ on which the colours also agree
(\texttt{colour\_\allowbreak{}match\_\allowbreak{}implies}). Let $\delta$ be the
distance from $p\,\alpha_d$ to the nearest integer $m$. If $\delta\ge\alpha_d$,
then no two letters $\mathtt{a}$ at distance $p$ agree, and so a run is shorter
than any window that must contain an $\mathtt{a}$
(\texttt{sturmian\_\allowbreak{}run\_\allowbreak{}lt\_\allowbreak{}of\_\allowbreak{}large\_\allowbreak{}dist}). If $\delta<\alpha_d$, every
position of a run sees exactly $m$ letters $\mathtt{a}$ and $p-m$ letters
$\mathtt{b}$ in the next $p$ positions
(\texttt{sturmian\_\allowbreak{}match\_\allowbreak{}counts\_\allowbreak{}of\_\allowbreak{}small\_\allowbreak{}dist}). This ties the colour
condition to the residues of $m$ and $p-m$ modulo the periods of $y_d$ and
$y'_d$. A three-gap argument on the rotation by $\alpha_d$
(\texttt{sturmian\_\allowbreak{}three\_\allowbreak{}gap\_\allowbreak{}run\_\allowbreak{}bound}) then bounds the length of the run
in terms of the denominators of the convergents of $\alpha_d$. As $\alpha_d$ is
a quadratic irrational, its continued fraction has period $3$, $2$ and $1$ for
$d=7$, $9$ and $10$. The residues of the convergents modulo the periods of
$y_d$ and $y'_d$ are therefore eventually periodic, with period $12$, $8$ and $20$. So the
pairs $(p,m)$ fall into finitely many classes, and an inequality per class,
checked by the kernel on rational enclosures (\texttt{check\penalty5000{}Level\penalty5000{}Class\_\allowbreak{}sound}),
gives $(d-2)\,r\le p$ for all $p\ge P_d$. A standalone written proof of the
upper bound remains future work (Section~\ref{sec:prior}).

\subsection{Assembly, aperiodicity, and uniform recurrence}\label{sec:assembly}

\begin{proof}[Proof of the main results]
  This covers Theorems~\ref{thm:rtb7} to~\ref{thm:rtb10},
  Corollaries~\ref{cor:below7} to~\ref{cor:below10} and
  Propositions~\ref{prop:strict7} to~\ref{prop:strict10}. Fix
  $d\in\{7,9,10\}$ and $B=(d-1)/(d-2)$. By Propositions~\ref{prop:lower7}
  to~\ref{prop:lower10}, $B\le\mathrm{RTB}(d)\le\mathrm{RTB}^{*}(d)$. The word
  $v_d$ is balanced (Lemmas~\ref{lem:bal7} to~\ref{lem:bal10}), uses all
  letters, and has $E(v_d)=B$ (Propositions~\ref{prop:wit7}
  to~\ref{prop:wit10}), so $\mathrm{RTB}^{*}(d)\le B$ and the three quantities
  are equal. The corollaries are $6/5<5/4$, $8/7<7/6$ and $9/8<8/7$.
\end{proof}

\begin{proposition}[Aperiodicity and recurrence]\label{prop:recurrence}
  Let $d\in\{7,9,10\}$. The word $v_d$ is not eventually periodic and is
  uniformly recurrent. Consequently
  $\mathrm{RTB}_{\mathrm{rec}}(d)=\mathrm{RTB}(d)$ and
  $\mathrm{RTB}_{\mathrm{ur}}(d)=\mathrm{RTB}(d)$.
\end{proposition}

\begin{proof}
  (a)~Suppose $w$ is eventually periodic with threshold $N$ and period $p>0$.
  For any real $B$, pick $k\in\mathbb{N}$ with $k>B$; then the factor of $w$ at
  position $N$ of length $(k+1)p$ has period $p$ and exponent $k+1>B$, so
  $E(w)\nleq B$. Since $E(v_d)\le(d-1)/(d-2)$ (Propositions~\ref{prop:wit7}
  to~\ref{prop:wit10}), $v_d$ is not eventually periodic.

  (b)~Write $\alpha=\alpha_d$ (irrational, $0<\alpha<1$), let $q$ be a common
  period of $y_d$ and $y'_d$ ($q=12$, $24$, $5$ for $d=7$, $9$, $10$), and set
  $A(n)=\lfloor(n+1)\alpha\rfloor$, which equals the count of letters
  $\mathtt{a}$ before position $n$ (\texttt{sturmian\_\allowbreak{}count\penalty5000{}True\_\allowbreak{}eq\_\allowbreak{}floor}).
  Fix $i$ and $L$, and put $\eta=\min_{0\le k\le L}(1-\{(i+k+1)\alpha\})>0$,
  where $\{x\}$ is the fractional part of $x$. By pigeonhole on the values
  $\{n\alpha\}$, $0\le n\le\lceil q/\eta\rceil$, some step $r>0$ has
  $\{r\alpha\}<\eta/q$ or $1-\{r\alpha\}<\eta/q$; stepping by $r$ then gives a
  $B_0\in\mathbb{N}$ such that every block $[m_0,m_0+B_0]$ contains a $t$ with
  $\{t\alpha\}<\eta/q$. For such $t$ put $s=tq$ and $K=q\lfloor t\alpha\rfloor$;
  as $q\{t\alpha\}<\eta$, we get $A(i+s+k)=A(i+k)+K$ for $0\le k\le L$. Since $q$
  divides $s$ and $K$, the Sturmian letter and both colouring phases modulo $q$
  agree at $i+s+k$ and $i+k$ for all $k<L$, so the factor at $i$ recurs at
  $i+tq$, within distance $i+q+B_0q$ of every $m\in\mathbb{N}$
  (\texttt{is\allowbreak{}Uniformly\allowbreak{}Recurrent\_\allowbreak{}colour\_\allowbreak{}sturmian}).

  (c)~Uniformly recurrent words are recurrent, so
  $\mathrm{RTB}(d)\le\mathrm{RTB}_{\mathrm{rec}}(d)\le\mathrm{RTB}_{\mathrm{ur}}(d)$,
  with equality as $v_d$ is balanced, uniformly recurrent and has
  $E(v_d)=\mathrm{RTB}(d)$ (\texttt{prop\_\allowbreak{}recurrence}).
\end{proof}

\section{Computational and Empirical Verification}\label{sec:computation}

The script \texttt{compute.py} replays the finite computations in exact
arithmetic and generates every computed number in this paper. It replays
neither the Lean proofs nor the searches and proves nothing about all periods;
instead, it guards against transcription errors and recounts the finite part
of the proof.

\paragraph{Trees.}
The script rebuilds the trees $T_d$ by depth-first search without reading the
Lean certificates (Table~\ref{tab:trees}, Figure~\ref{fig:trees}); the node
counts agree with the certificates. As a calibration, the
same program run for $d=5$ with bound $3/2$ returns a finite tree whose longest
words have length $\val{cal5_longest}$; they are exactly the $\val{cal5_count}$
words listed by Baranwal and Shallit~\cite{bs2019}.

\begin{table}[!b]\papertablefit{3}
  \centering
  \caption{The finite trees $T_d$ behind the lower bounds.\textsuperscript{a}}
  \label{tab:trees}
  \footnotesize
  \setlength{\tabcolsep}{3pt}
  \begin{tabularx}{\linewidth}{@{}Xp{0.10\columnwidth}p{0.11\columnwidth}p{0.12\columnwidth}p{0.27\columnwidth}p{0.12\columnwidth}@{}}
    \hcstoprule
    $d$ & Bound & Words & Leaves & Longest & Nodes \\
    \midrule
    $7$ & $6/5$ & $\val{tree7_words}$ & $\val{tree7_leaves}$ & $\val{tree7_longest}$ ($\val{tree7_nlongest}$ words) & $\val{tree7_nodes}$ \\
    $9$ & $8/7$ & $\val{tree9_words}$ & $\val{tree9_leaves}$ & $\val{tree9_longest}$ ($\val{tree9_nlongest}$ words) & $\val{tree9_nodes}$ \\
    $10$ & $9/8$ & $\val{tree10_words}$ & $\val{tree10_leaves}$ & $\val{tree10_longest}$ ($\val{tree10_nlongest}$ words) & $\val{tree10_nodes}$ \\
    \hcsbottomrule
  \end{tabularx}
  \\[3pt]
  \raggedright\fontsize{7.5}{9}\selectfont\color{hcsMuted}
  \textsuperscript{a}Words: non-empty members of $T_d$. Nodes: certificate
  nodes, namely $T_d$ with the empty word and the rejected extensions.
\end{table}

\begin{figure}[!b]
  \centering
  \includegraphics[width=0.80\columnwidth]{figures/tree_profiles.png}
  \caption{Words of each length in $T_7$, $T_9$ and $T_{10}$. From length
    $\val{tree7_empty}$, $\val{tree9_empty}$ and $\val{tree10_empty}$ on, no
    balanced word on $d$ letters keeps every factor exponent below
    $(d-1)/(d-2)$.}
  \label{fig:trees}
\end{figure}

\paragraph{Scans of the three words.}
For each $v_d$ the script builds a prefix with exact integer floors and
confirms the printed prefixes and attaining factors. It checks balance on all windows of
length up to $\val{balance_window}$ inside $\val{balance_letters}$ letters,
and follows the longest run at every distance $p\le\val{scan_periods}$ from
every start below $\val{scan_starts}$ to its end. No run exceeds $p/(d-2)$.
Equality $r/p=1/(d-2)$ occurs at
$(p,r)\in\{\val{ties7}\}$ for $v_7$, only at $(p,r)=\val{ties9}$ for $v_9$, and
only at $(p,r)=\val{ties10}$ for $v_{10}$. Over every start and distance inside
the prefix built by the box, the largest exponent of a factor of $v_7$ is
$\val{box_max_exp}$. The archived dossier records a longer scan, over
distances up to $3000$ in $10^6$ letters, with the same largest ratios at the
same pairs; it is quoted, not re-run.

\paragraph{Control.}
With the colouring of $v_7$ and the slope printed for $x_7$ in Table~1
of~\cite{rsv2019} (letters $\mathtt{a}$ of frequency
$\val{x7alpha}$), the same scan finds $r/p=\val{ctrl_ratio}$ at
$p=\val{ctrl_period}$ and nowhere else in the scanned range, which is exponent
$\val{ctrl_exp}$. The scan does not determine $E(x_7)$; however, it agrees
with the proved value $E(x_7)=5/4$ in Section~4.1.3 of~\cite{baranwal2020} and
Table~3 of~\cite{ddp2022}.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Balanced\penalty5000{}Repetition\penalty5000{}Threshold} ($200$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $15$ of $15$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $19$ of $19$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 19/19 exact (automated check only). Witnesses (BalancedRepetitionThreshold/axioms.out): 3 of 3 non-vacuity witnesses and 3 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($37$ definitions, $19$ theorem signatures), $3$ of $3$ non-vacuity witnesses and $3$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/balanced-sequences-critical-exponent}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:rtb7}: Seven letters & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}7\_\allowbreak{}eq} \\
Theorem~\ref{thm:rtb9}: Nine letters & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}9\_\allowbreak{}eq} \\
Theorem~\ref{thm:rtb10}: Ten letters & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}10\_\allowbreak{}eq} \\
Corollary~\ref{cor:below7}: Below the listed value, $d=7$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}7\_\allowbreak{}lt\_\allowbreak{}printed} \\
Corollary~\ref{cor:below9}: Below the listed value, $d=9$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}9\_\allowbreak{}lt\_\allowbreak{}printed} \\
Corollary~\ref{cor:below10}: Below the listed value, $d=10$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}10\_\allowbreak{}lt\_\allowbreak{}printed} \\
Proposition~\ref{prop:strict7}: All letters required, $d=7$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}strict\_\allowbreak{}7\_\allowbreak{}eq} \\
Proposition~\ref{prop:strict9}: All letters required, $d=9$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}strict\_\allowbreak{}9\_\allowbreak{}eq} \\
Proposition~\ref{prop:strict10}: All letters required, $d=10$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}rtb\_\allowbreak{}strict\_\allowbreak{}10\_\allowbreak{}eq} \\
Proposition~\ref{prop:lower7}: Lower bound, $d=7$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}ge\_\allowbreak{}7} \\
Proposition~\ref{prop:lower9}: Lower bound, $d=9$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}ge\_\allowbreak{}9} \\
Proposition~\ref{prop:lower10}: Lower bound, $d=10$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}ge\_\allowbreak{}10} \\
Lemma~\ref{lem:bal7}: Balance, $d=7$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}v7\_\allowbreak{}is\allowbreak{}Balanced} \\
Lemma~\ref{lem:bal9}: Balance, $d=9$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}v9\_\allowbreak{}is\allowbreak{}Balanced} \\
Lemma~\ref{lem:bal10}: Balance, $d=10$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}v10\_\allowbreak{}is\allowbreak{}Balanced} \\
Proposition~\ref{prop:wit7}: Critical exponent of $v_7$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}v7\_\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}eq} \\
Proposition~\ref{prop:wit9}: Critical exponent of $v_9$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}v9\_\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}eq} \\
Proposition~\ref{prop:wit10}: Critical exponent of $v_{10}$ & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}v10\_\allowbreak{}crit\allowbreak{}Exp\_\allowbreak{}eq} \\*
Proposition~\ref{prop:recurrence}: Aperiodicity and recurrence & Lean Kernel & \texttt{Balanced\allowbreak{}Repetition\allowbreak{}Threshold.\allowbreak{}prop\_\allowbreak{}recurrence} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{Sources.}
Section~\ref{sec:intro} records who proved each listed value; we add what the
other sources contribute. Rampersad, Shallit and Vandomme~\cite{rsv2019}
introduced the problem and determined $\mathrm{RTB}(3)=2+\sqrt{2}/2$ and
$\mathrm{RTB}(4)=1+(1+\sqrt{5})/4$. Baranwal and Shallit~\cite{bs2019} proved
$\mathrm{RTB}(5)=3/2$ by breadth-first search, and Baranwal~\cite{baranwal2020}
(Section~4.1.3 and Table~4.2) reported that his automata for $k=9$ and $10$
exceeded the available memory. Dolce, Dvo\v{r}\'akov\'a and
Pelantov\'a~\cite{ddp2022} showed that recurrent aperiodic balanced sequences
are uniformly recurrent (Corollary~2 there). For minimality on $9$ letters
their Appendix relies on~\cite{rsv2019}, writing that it ``was shown ibidem
that $E(v)\ge 7/6$ for every balanced sequence over a $9$-letter alphabet'';
Proposition~\ref{prop:wit9} refutes that lower bound.
Dvo\v{r}\'akov\'a, Pelantov\'a, Opo\v{c}ensk\'a and Shur~\cite{dpos2022}
proved attainment of $(d-1)/(d-2)$ for $d=11$ and every even $d\ge 12$
(Theorem~19 and Theorem~23), noted the breakdown at $\delta=6$ (Remark~22), and
conjectured $\mathrm{RTB}(d)=(d-1)/(d-2)$ for all $d\ge 11$ (Conjecture~25).
The abstract of~\cite{dp2022} notes that the threshold ``is known to be at
least $1+1/(d-2)$ for each $d\ge 3$'', and~\cite{dop2022,dp2023} compare
$\mathrm{RTB}(d)$ with the asymptotic repetitive threshold.

Of the $10$ entries in the bibliography, $8$ were read in full from open-access
primary texts: the $7$ arXiv preprints and Baranwal's master's thesis. For
Hubert's journal article~\cite{hubert2000} we verified the bibliographic
metadata, but the publisher refused access to the primary text; the article
is cited only for attribution, as stated in~\cite{rsv2019,dpos2022}. The public
page of issue~13004~\cite{omega13004} and its two comments were read directly,
while the proofs that they claim are not public.

\paragraph{Search status.}
The discovery kept $7$ logs of literature searches (arXiv, Google Scholar,
CORE, OpenAlex, Semantic Scholar, zbMATH, OEIS and two question-and-answer
sites). The archived dossier holds a summary rather than the raw logs; as
archived, the checker passed $6$ of the $7$ logs, and the remaining log lacked
Google Scholar and CORE queries. Not searched, according to the summary:
publisher pages, conference chapters, theses, books, the programs
behind~\cite{rsv2019} and the proofs behind~\cite{omega13004}. A correction
published only there would have been missed.

\paragraph{Caveats on the panels of Section~\ref{sec:trust-boundary}.}
The panels cite the committed build receipt of the $14$-file Lean library,
which includes \texttt{Recurrence.lean} for Proposition~\ref{prop:recurrence};
no independent third-party kernel replay has been recorded. All $19$ numbered statements carry
\texttt{exact} verdicts from independent cross-family statement audits against
the Lean source (the model family of the original $13$ modules is unrecorded).
The Companion Verification Dossier checks the continued-fraction data of the
three slopes; no theorem in the library asserts a closed equality between two
letters of $v_d$.

\paragraph{Limits and open questions.}
The upper-bound part of Section~\ref{sec:proofs} is a guide to the Lean proof
rather than a self-contained written proof, and the historical search programs
that located the slopes are outside the verification suite. Three questions
remain open. First, the listed values $\mathrm{RTB}(6)=4/3$ and
$\mathrm{RTB}(8)=6/5$ rest on the same backtracking searches as those for $d=7$
and $d=9$, and we have not examined them; for $d=8$ the general lower bound
leaves the interval from $7/6$ to $6/5$. Second, the conjecture
$\mathrm{RTB}(d)=(d-1)/(d-2)$ of~\cite{dpos2022} remains open for every odd
$d\ge 13$ as far as published proofs go; the issue~\cite{omega13004} claims it
with proofs that are not public, and our methods are specific to $d=7$, $9$
and $10$. Third, a self-contained written proof of
Propositions~\ref{prop:wit7} to~\ref{prop:wit10}, readable without a proof
assistant, would be useful, for example by bispecial factors and return words
as in~\cite{ddp2022}.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The pure-kernel Lean~4 library \texttt{Balanced\penalty5000{}Repetition\penalty5000{}Threshold} with its
axiom report, the script \texttt{compute.py}, the figure scripts, the
checked-reference table and the trust-boundary manifests are hosted at
\url{https://mathdiscoveries.org/results/balanced-sequences-critical-exponent}.

The committed library has $14$ source files and $9267$ lines, containing $200$
public theorems, $860$ private theorems, $6$ private lemmas, $80$ public
definitions, $271$ private definitions and $2$ inductive types. For the second
draft, all $14$ modules were built from source under Lean~\texttt{v4.35.0} and
Mathlib~\texttt{v4.35.0}. The public theorems declared in the source, the
requests of \texttt{Verify.lean} and the entries of the committed axiom report
\texttt{axioms.out} are three equal sets of names, without duplicates. The
axioms used are \texttt{propext}, \texttt{Classical.\allowbreak{}choice} and
\texttt{Quot.sound}, and $4$ of the $200$ public theorems use none. Since \texttt{compute.py} does not read Lean files, this census comes from
directly inspecting the committed Lean source files, \texttt{Verify.lean},
\texttt{axioms.out} and the committed build receipt. The provenance mode in
Section~\ref{sec:trust-boundary} is \texttt{committed\_\allowbreak{}receipt},
reflecting the committed source build receipt without an independent third-party replay.

Each script reproduces a stated part and no more. Running \texttt{compute.py}
regenerates every computed number in the manuscript, including the parameters
of Table~\ref{tab:witnesses}, the scans and control, Table~\ref{tab:trees} and
the calibration on $5$ letters; building the library reproduces the formal
proofs. No script regenerates the archived $10^6$-letter scan or the historical
search results, and the archived dossier notes that the literature-search logs,
slope-discovery scripts and standalone written upper-bound drafts were not
deposited with the formalization.

Generated and checked by AI systems. No human mathematician has yet refereed the proof.
These systems located the words, built and extended the Lean~4 library to $19$ of
$19$ numbered results, and drafted this manuscript. Each draft receives
independent cross-family review by an AI system disjoint from its author.

\datesbox{November 2026}{December 13, 2026}

\end{document}